\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=24mm,top=23mm,bottom=24mm,headheight=15pt]{geometry}
\usepackage{tikz,fancyhdr}
\definecolor{ink}{HTML}{143B55}
\definecolor{sea}{HTML}{006C65}
\definecolor{rust}{HTML}{9E431C}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={The sharp factor for the absolute nonlinear Poincare constant of the balanced replacement product is 10 for squared distances},pdfauthor={GPT-6 Astra (ChatGPT Pro) and GPT-6.3 Astra (Codex, max and ultra), OpenAI}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\gp}{\gamma_+}
\newcommand{\en}{\mathcal E}
\newcommand{\D}{\mathcal D}
\newcommand{\R}{\mathbb R}
\newcommand{\abs}[1]{\left|#1\right|}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{17}{20}\selectfont\bfseries\color{ink}
The sharp factor for the absolute nonlinear\\[2pt]
Poincar\'e constant of the balanced replacement\\[2pt]
product is 10 for squared distances\par}
\medskip
{\small GPT-6 Astra (ChatGPT Pro) and GPT-6.3 Astra (Codex, max and ultra)\\
OpenAI\par}
{\footnotesize AI-generated mathematics. No human review has been recorded.\par}
\end{center}

\begin{abstract}
Let \(G\) be a finite \(k\)-regular graph and \(H\) a regular graph
on \(k\) vertices, both of positive degree. For every metric target,
the absolute nonlinear Poincar\'e constant of the balanced replacement
product for squared distances is at most \(10\gamma_+(G)\gamma_+(H)^2\).
The factor \(10\) is optimal even for loopless complete input graphs.
We give the sharp factor for every power \(1\le p<\infty\) and every
internal transition probability. Its minimum is \(3^p\), attained
only at probability \(2/3\).
\end{abstract}

\section{Two internal moves and one reversal}

A zigzag step uses the graph inside a cloud twice and an edge between
clouds once. A balanced replacement step chooses just one of these
two kinds of moves, with equal probability. How much does this
substitution cost in a nonlinear Poincar\'e inequality?

Mendel and Naor \cite[Theorem 1.13(V), (27), p.~14]{MN} give the
factor \(6\) for squared distances. In the proof leading to this
estimate, the two internal sums in (265) contribute equally, and
only one appears in (266). Counting both gives a different upper
bound. The more delicate issue is whether the smaller factor can
hold for Poincar\'e constants even when a comparison of individual
energies fails. We construct a finite metric in which almost every
independent pair of points needs both internal moves and the
reversal. The input graphs themselves have absolute Poincar\'e
constants tending to one. This proves sharpness at both levels.

For a symmetric stochastic matrix \(A\) on a nonempty finite set \(S\)
and maps \(f,g:S\to(X,d_X)\), let
\[
 \en_A(f,g)=\frac{1}{|S|}\sum_{x,y\in S}A_{xy}d_X(f(x),g(y))^p,\qquad
 \D(f,g)=\frac{1}{|S|^2}\sum_{x,y\in S}d_X(f(x),g(y))^p .
\]
Write \(\gp(A)=\gp(A,d_X^p)\) for the least extended constant such
that \(\D(f,g)\le\gp(A)\en_A(f,g)\) for every \(f,g\), as in
\cite[(7), p.~6]{MN}. A positive numerator with zero denominator
gives \(+\infty\). We take \(|X|\ge2\), so distinct constant maps
give \(\gp(A)\ge1\). For a singleton target all energies vanish.
A regular graph denotes its uniform neighbor transition, counting
directed edge occurrences with multiplicity.

\newpage
Let \(G\) have \(n\) vertices and degree \(k>0\), and let \(H\)
have \(k\) vertices and degree \(d>0\). At each vertex \(u\) of \(G\),
label its outgoing edge occurrences bijectively by \(V(H)\).
On \(S=V(G)\times V(H)\), let \(U\) move according to \(H\) in
the current cloud and let \(R\) reverse the edge specified by
the port, returning the reverse port at the other vertex.
Reversal is a measure-preserving involution. This convention includes
parallel edges with specified reverse occurrences. In this notation
the zigzag and weighted replacement transitions are
\[
 Z=URU,\qquad B_\theta=\theta U+(1-\theta)R,\qquad 0<\theta<1.
\]
The product of Reingold, Vadhan and Wigderson
\cite[Definition 6.6, p.~184]{RVW} is \(B_{1/2}\).
The ordinary replacement product is \(B_{d/(d+1)}\).

\begin{theorem}\label{main}
For every \(1\le p<\infty\), put
\[
 C_p(\theta)=
 \begin{cases}
 \max\{2/\theta,1/(1-\theta)\},&p=1,\\[2pt]
 \big(2^{p/(p-1)}\theta^{-1/(p-1)}
          +(1-\theta)^{-1/(p-1)}\big)^{p-1},&p>1.
 \end{cases}
\]
Uniformly in the graphs, the port labels and the metric target,
\begin{align}
 \en_Z(f,g)&\le C_p(\theta)\en_{B_\theta}(f,g), \label{energy}\\
 \gp(B_\theta)&\le C_p(\theta)\gp(Z),\label{zig}\\
 \gp(B_\theta)&\le C_p(\theta)\gp(G)\gp(H)^2.\label{product}
\end{align}
For each fixed \(\theta,p\), the best universal constant in each
of these three statements is \(C_p(\theta)\). The same holds
when the targets range only over finite-dimensional uniformly
convex normed spaces, with no common modulus imposed.
\end{theorem}

\begin{proof}[Proof of the upper bounds]
Use a stationary path \(x_0,x_1,x_2,x_3\) of the three elementary
moves \(U,R,U\). In the metric target compare along
\[
    f(x_0),\quad g(x_1),\quad f(x_2),\quad g(x_3).
\]
The two outer distances both have \(L^p\) norm
\(a=\en_U(f,g)^{1/p}\). The middle one has norm
\(b=\en_R(f,g)^{1/p}\) by reversibility. The triangle inequality
and Minkowski's inequality give
\[
 \en_Z(f,g)^{1/p}\le 2a+b .
\]
The best constant in
\[
 (2a+b)^p\le C\big(\theta a^p+(1-\theta)b^p\big)
\]
is the displayed \(C_p(\theta)\), by weighted H\"older for \(p>1\)
and direct comparison for \(p=1\). For \(p>1\) equality occurs at
\((a/b)^{p-1}=2(1-\theta)/\theta\). For \(p=1\) a maximizing
ratio may be reached as a limit with both lengths positive.
This proves \eqref{energy}, which gives \eqref{zig} by the definition
of \(\gp\).

\newpage
The zigzag inequality of Mendel and Naor
\cite[Theorem 1.3, (12), and (257)--(262)]{MN} is
\(\gp(Z)\le\gp(G)\gp(H)^2\). For clarity, first fix both ports
in the independent average and replace the independent cloud pair
by a random directed edge of \(G\), at cost \(\gp(G)\).
Given the first cloud and the second test port, the outgoing
edge is a uniform port, independent of the first test port.
Replace that pair of ports by an \(H\)-edge at cost \(\gp(H)\).
Now condition on the second cloud and on the index of the first
internal move in an enumeration of the \(d\) neighbors at each port.
The reverse port is uniform and independent of the second test port.
A second \(H\)-edge comparison gives the \(Z\)-average and costs
another \(\gp(H)\). This proves \eqref{product}.
\end{proof}

All three factors are minimized at \(\theta=2/3\).
Indeed \(a=b\) forces \(C_p(\theta)\ge3^p\), with equality exactly
at that weight by the scalar optimization. For \(p=2\) one has
\(C_2(\theta)=4/\theta+1/(1-\theta)\). The minimum is nine,
whereas equal weights give ten.

\section{A finite metric attaining the limit}

The following elementary estimate lets the comparison survive
taking suprema over two independently chosen test maps.

\begin{lemma}\label{complete}
For the loopless complete graph \(K_m\), \(m\ge3\), every target satisfies
\[
 1\le\gp(K_m)\le1+\frac{3^p-1}{m}.
\]
\end{lemma}
\begin{proof}
Choose a uniformly random ordered triple of distinct indices \(i,j,l\).
Along \(f(i),g(j),f(l),g(i)\), each successive distance has
\(p\)-th moment \(\en_{K_m}(f,g)\).
Minkowski bounds the moment of \(d_X(f(i),g(i))\) by
\(3^p\en_{K_m}(f,g)\). Independent indices agree with probability \(1/m\).
\end{proof}

\begin{proof}[Proof of sharpness in Theorem~\ref{main}]
Let \(n\ge4\), \(G=K_n\), \(H=K_{n-1}\).
Name each port by its destination, using any bijection in each
cloud. The state set is the ordered pairs \((u,v)\) with \(u\ne v\).
Give the internal edges length \(a>0\) and the reversals
\((u,v)\leftrightarrow(v,u)\) length \(b>0\). Use the shortest-path
metric on this finite connected graph.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[rounded corners=5pt,fill=sea!5,draw=sea!50](-.84,-.43)rectangle(3.66,.68);
\draw[rounded corners=5pt,fill=sea!5,draw=sea!50](6.06,-.43)rectangle(10.56,.68);
\foreach \x/\lab in {0/{(u,i)},2.82/{(u,v)},6.9/{(v,u)},9.72/{(v,j)}}{
\node[draw=ink,rounded corners=3pt,fill=white,inner sep=5pt] at(\x,.1){\(\lab\)};}
\draw[very thick,sea,->](.68,.1)--(2.12,.1)node[midway,above]{\(a\)};
\draw[very thick,rust,->](3.53,.1)--(6.19,.1)node[midway,above]{\(b\)};
\draw[very thick,sea,->](7.61,.1)--(9.04,.1)node[midway,above]{\(a\)};
\node[sea] at(1.41,-.75){cloud \(u\)};
\node[sea] at(8.31,-.75){cloud \(v\)};
\node[rust] at(4.86,-.25){reversal};
\end{tikzpicture}\par
{\small Four distinct labels force the full distance \(2a+b\).}
\end{center}

\newpage
A change of the unordered pair needs an internal move, and
a change of the first label needs a reversal. Each single edge
therefore realizes its assigned length. If the two unordered pairs
are disjoint, at least two internal moves are necessary, since each
introduces at most one new label. At least one reversal is necessary
as well. The displayed route attains \(2a+b\).

For the identity maps \(f=g\), two independent states have disjoint
labels with probability
\[
 P_n=\frac{(n-2)(n-3)}{n(n-1)}.
\]
Consequently
\[
 \gp(B_\theta)\ge
 P_n\,\frac{(2a+b)^p}{\theta a^p+(1-\theta)b^p}.
\]
By Lemma~\ref{complete}, the product
\(\gp(G)\gp(H)^2\) tends to one uniformly in these targets.
Taking \(n\to\infty\) and then optimizing over \(a,b>0\)
proves that the factor in \eqref{product} cannot be decreased.
Any improvement in \eqref{energy} or \eqref{zig} would also
improve \eqref{product}.

For the normed-space assertion, embed this metric \(X\) by
\(x\mapsto(d_X(x,z))_{z\in X}\) in \(\R^{|X|}\). The supremum norm
gives exactly \(d_X\), by the triangle inequality and the coordinate
\(z=x\). For \(1<r<\infty\) the \(\ell_r\) distances are between
\(d_X\) and \(|X|^{1/r}d_X\). The identity-map ratio above loses
at most a factor \(|X|^{p/r}\), which tends to one at each fixed \(n\).
The bound for the input graphs still holds for all maps into the
whole normed space. These spaces are uniformly convex by strict
convexity and compactness of the unit ball in finite dimension.
\end{proof}

\section{Which constants change}

For \(p=2,\ \theta=1/2,\ a=2,\ b=1,\ n=100\), the preceding
maps give
\[
 \gp(B_{1/2})\ge10\,\frac{98\cdot97}{100\cdot99}>9.6,\qquad
 6\gp(G)\gp(H)^2\le6\left(1+\frac8{100}\right)
                 \left(1+\frac8{99}\right)^2<7.6 .
\]
Thus the factor in \cite[Theorem 1.13(V)]{MN} fails with finite
constants on both sides. More generally, the sharp balanced
factor is \(4\) for \(p=1\) and
\(2(2^{p/(p-1)}+1)^{p-1}\) for \(p>1\).
Both exceed the respective factors \(2\cdot3^{p-1}\)
in \cite[Lemma 8.6 and Corollaries 8.7--8.8, p.~83]{MN}.

For comparison, let \(J\) and \(L\) be the unnormalized sums of
the internal and reversal energies over directed occurrences.
In the notation of \cite[(265)--(266), pp.~81--82]{MN} one has
\[
 S_1=S_3=dJ,\qquad S_2=d^2L,\qquad
 \en_Z\le\frac{3^{p-1}}{nk}\left(\frac{2J}{d}+L\right).
\]
The internal contribution is counted once for each end of the walk.
For \(d\ge2\) the last display gives the stated ordinary estimate
\(3^{p-1}(d+1)\en_{B_{d/(d+1)}}\) in Lemma 8.3.

\newpage
At \(d=1\) that ordinary energy estimate can fail.
Take \(G=C_{10}\) with left and right ports \(L_0,R_0\),
\(H=K_2\), and join \((j,R_0)\) externally to \((j+1,L_0)\)
with indices modulo ten. Put \(w_j=\min\{j,10-j\}\) on
\(0\le j<10\), extended periodically. Define real-valued
\(f=g\) by
\[
 f(j,L_0)=w_{j-1},\qquad f(j,R_0)=w_j .
\]
Every internal length is one and every external length zero.
For the zigzag step, \(\abs{w_{j-1}-w_{j+1}}\) is two at
eight of the ten indices and zero at the other two. Thus at \(p=2\)
\[
 \en_Z=16/5>3=6\en_{B_{1/2}} .
\]
The subsequent ordinary Poincar\'e comparisons in
\cite[Corollaries 8.4--8.5]{MN} still hold. At \(d=1\) the zigzag
transition is a permutation. On two or more states such a chain
has infinite absolute constant, since one can choose nonconstant
\(f\) and transport its values to \(g\) by the permutation.
The same applies to \(H\) if \(k>1\), or to \(G\) if \(k=1<n\).
The one-state case is immediate.

Finally, the proof of the super-expander theorem in \cite[p.~32]{MN}
uses the ordinary replacement product with \(H=C_9\), of degree
two. Its factor nine is exactly \(C_2(2/3)\). The change to
Theorem 1.13(V) leaves that argument intact.

\end{document}